\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{lmodern,amssymb}
\usepackage[width=148mm,height=233mm,hcentering,headsep=6mm,footskip=11mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{23,61,98}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,
  urlcolor=inkblue,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\End}{End}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\kk}{\overline K}
\newcommand{\cc}{\mathfrak c}
\newcommand{\cD}{\mathcal D}

\newcommand{\cP}{\mathcal P}
\newcommand{\FF}{\mathbf F}
\newcommand{\vp}{\varpi}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Rea}{Re}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\parbox{.99\textwidth}{\centering\Large\bfseries \@title\par}\end{center}}
\renewcommand{\@setauthors}{\vskip5pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip7pt}
\makeatother
\title[Fourfolds over maximal abelian extensions]
{Abelian fourfolds without nonzero points\\ over maximal abelian extensions}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{2 January 2027}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},
  pdftitle={Abelian fourfolds without nonzero points over maximal abelian extensions}}
\begin{document}
\begin{abstract}
Let $D$ be any smooth projective connected complex curve and put
$K=\mathbf C(D)$. We construct absolutely simple principally polarized
abelian fourfolds $A/K$ for which $A(K^{\mathrm{ab}})=\{0\}$.
They are geometrically nonisogenous to constant abelian varieties and
satisfy $\operatorname{End}_{\overline K}(A)=\mathbf Z[i]$ and
$\operatorname{End}_K(A)=\mathbf Z$. There are continuum many geometric
isogeny classes of such examples. Given any algebraic extension $L/K$
of degree less than the cardinality of the continuum, we can also
require $A(L^{\mathrm{ab}})=\{0\}$. In particular
$\mathbf C(t)^{\mathrm{ab}}$ is not a large field. The proof uses
the rationality of a quotient of a unitary period domain and a
criterion for twists by finite abelian groups. Evaluating sections
at two fibers allows arbitrary ramification in the auxiliary extensions.
\end{abstract}
\maketitle

\section{Introduction}

For a field $F$ write $F^{\ab}$ for its maximal abelian extension in
a fixed algebraic closure. An elliptic curve over an infinite field
of characteristic zero has infinitely many points over $F^{\ab}$.
It suffices to vary the first coordinate in a Weierstrass equation
and take square roots. We construct abelian varieties over complex
function fields for which even the full abelian extension supplies
only the origin.

\begin{theorem}\label{thm:main}
Let $D$ be any smooth projective connected complex curve and $K=\C(D)$.
There are principally polarized abelian varieties $A/K$ of dimension
four satisfying all three conditions below.
\begin{enumerate}
\item $A$ is absolutely simple and $A_{\kk}$ is not isogenous to the
base change of any abelian variety over $\C$.
\item $\End_{\kk}(A)=\Z[\ii]$ and $\End_K(A)=\Z$.
\item $A(K^{\ab})=\{0\}$.
\end{enumerate}
There are $\cc=|\C|$ pairwise geometrically nonisogenous examples.
In particular one can take $K=\C(t)$.
\end{theorem}

Throughout, a principal polarization over a field means an isomorphism
$A\to A^\vee$ over that field which geometrically is a polarization.
All homomorphisms of abelian varieties preserve the origin.

\begin{theorem}\label{thm:strong}
Fix in advance an algebraic extension $L/K$ with $[L:K]<\cc$.
All conclusions of Theorem~\ref{thm:main} hold with the additional
requirements
\[
           A(L^{\ab})=\{0\},\qquad \End_L(A)=\Z .
\]
For each of $\cc$ geometric isogeny classes one can take $\cc$ examples
geometrically isomorphic as polarized varieties and pairwise
nonisogenous over $L^{\ab}$.
\end{theorem}

The choice of $A$ may depend on $L$. For instance, $L$ can be the
compositum of all finite extensions unramified outside a prescribed
countable set. The strict cardinal bound cannot be dropped in general,
since one could then take $L=\kk$.

\subsection{Scope and comparison}
Two open problems over number fields concern the size of point groups
in abelian extensions. Frey and Jarden asked whether every nonzero
abelian variety over a number field has infinite rank over its maximal
abelian extension \cite[p.~127]{FJ}, \cite[Section 1]{Pe}. Coates
conjectured that for an elliptic curve over $\Q$ the group of points
over the compositum of the cyclotomic $\Z_p$-extensions of $\Q$ for
all primes $p$ is finitely generated \cite[slides 141--145]{Maz}.

Petersen \cite[Theorem 1.1]{Pe} proves the infinite rank assertion
over Hilbertian fields for nonzero quotients of Jacobians of abelian
Galois covers of $\PP^1$. His Remark~1.2(2) asks whether every simple
abelian variety admits such a presentation. In Section~\ref{sec:period} we
prove a geometric obstruction to this presentation in the family
used for our construction.

Over $\C(D)$ there is a distinction between bounding the ramification
locus and allowing it to vary. For a fixed nonempty open $U\subset D$,
Dolce and Tropeano \cite[Theorem A]{DT} give a structure theorem over
the maximal abelian extension unramified over $U$. In particular, with
zero geometric trace the group there is finitely generated and is
attained at a finite level. Their Proposition~6.3 gives unbounded rank
for the Legendre curve as new branch points are admitted. Our result
concerns particular fourfolds and the full union over all $U$.
A different restriction occurs in Ulmer's theorem \cite[Theorem 1.1]{Ul}
on very general elliptic surfaces, where the extending function field
is itself rational.

\subsection{Proof strategy}
First we show how to turn the absence of rational curves in certain
finite quotients of the fibers into a restriction on all points of
a twist. For a fourth-order automorphism $T$ with $T^2=-1$ the
restriction will be $4P=0$. A finite monodromy calculation will
exclude the remaining two-torsion. In this argument the scalar
$\ii\in\C$ is fixed by Galois, while the automorphism $T$ representing
it in the endomorphism ring is conjugated to $T^{-1}$.

To obtain the required family on a rational base we use Gaussian
multiplication of signature $(2,2)$. Forgetting the choice between
$T$ and $T^{-1}$ allows us both to use a polynomial ring of symmetric
Hermitian modular forms and to realize the required Galois action.
A lift of finite monodromy over a punctured line gives an actual
abelian scheme. We pass to the prescribed curve before choosing the
ramification of the twist.

\section{Sections through a specified point}\label{sec:sections}

Say that a complex abelian variety $V$ satisfies condition $(*)$ if
every morphism $C\to V$ is constant whenever $C$ is a smooth connected
projective curve admitting a finite abelian Galois map to $\PP^1$.

\begin{lemma}\label{lem:quot}
If $V$ satisfies $(*)$, every quotient $V^m/H$ by a finite abelian
group contains no rational curves.
\end{lemma}
\begin{proof}
Pull a map from $\PP^1$ back along the finite quotient. The distinct
points of the geometric generic fiber form a transitive $H$-set $H/J$.
The absolute Galois group of $\C(t)$ acts by permutations commuting
with $H$. Such permutations are translations by elements of $H/J$,
an abelian group. Consequently a lift exists over a finite abelian
extension. On its smooth complete curve the lift extends by properness
and each coordinate is constant. This works even for maps lying
entirely in the branch image.
\end{proof}

\begin{lemma}\label{lem:count}
Let $S$ be a smooth connected complex curve, possibly open, and let
$Z\to S$ be projective. If $Z_b$ contains no rational curve, at most
countably many sections take a specified value $z\in Z_b$ at $b$.
\end{lemma}
\begin{proof}
Take a projective compactification over the smooth complete model
$\bar S$ that agrees with $Z$ over $S$. To obtain one, take the closure
of the graph in a projective compactification of $Z$ times $\bar S$.
Properness over $S$ ensures that no points are added over $S$. Each section extends uniquely to
$\bar S$ by properness. Graph Hilbert schemes, indexed by Hilbert
polynomial, parameterize the extended sections with the specified
value in countably many schemes of finite type. If there were
uncountably many, there would be a nonconstant algebraic family
parameterized by an open subset $T^\circ$ of a smooth projective curve
$T$. This follows by taking a curve in a positive-dimensional reduced
parameter component.

Consider the resulting rational map $S\times T\dashrightarrow Z$
over $S$. It is defined away from finitely many points. Resolving it
by point blowups \cite[Tag 0C5H]{St}, the exceptional fibers over
$\{b\}\times T$ are connected unions of rational curves and map to
points in $Z_b$. Thus the projection of the graph closure is proper
and quasi-finite near $\{b\}\times T$, hence an isomorphism there by
normality \cite[Tag 0BFP]{St}. Removing from $S$ the projections of
the other indeterminacies gives a morphism on $S_0\times T$ with
$b\in S_0$. A relatively ample line bundle pulls back to degree zero
on $\{b\}\times T$, since the family takes the value $z$ there. The
degree is constant on $S_0$, so every copy of $T$ is contracted. The
sections coincide on a dense open and therefore everywhere, a
contradiction.
\end{proof}

\begin{corollary}\label{cor:two}
Let $S\to U$ be a finite \'etale cover of smooth connected curves
with $S$ connected. Suppose that for each of countably many projective
$Z\to S$ with zero section, all but countably many fibers contain no
rational curves. One can choose distinct $b_1,b_2\in U(\C)$ such that,
for every one of these $Z$, a section vanishing at one lift of each
$b_j$ is the zero section.
\end{corollary}
\begin{proof}
Choose $b_1$ with all fibers over it as required. For every lift,
Lemma~\ref{lem:count} leaves only countably many sections through zero.
Each nonzero section has finitely many zeros because $Z$ is separated.
Avoid their projections when choosing $b_2$. Both choices permit
the further exclusion of any prescribed set of size less than $\cc$.
\end{proof}

\section{A criterion for abelian twists}\label{sec:twists}

Let $B/K$ be an abelian variety with an abelian scheme model
$\cB\to U$ on a nonempty open of $D$. Assume that all but countably
many fibers satisfy $(*)$. Let $H\subset\operatorname{Aut}_{\kk}(B)$
be a finite abelian group of origin-preserving automorphisms stable
under Galois. Take a finite Galois splitting field $K'/K$ for $H$
with group $\Gamma$. After shrinking $U$ it corresponds to a connected
finite \'etale cover $S\to U$, and all the automorphisms act on
$\cB_S$. Define
\[
 J=\langle\,\gamma(h)h^{-1}:h\in H,\ \gamma\in\Gamma\,\rangle\subset H .
\]
The common fixed subgroup $B^J$ is defined over $K$. It need not be
connected. For a cocycle with values in $H$ our convention is that the
twisted action on $B(\kk)$ is $x\mapsto c_\sigma\sigma(x)$.

\begin{theorem}\label{thm:criterion}
There exists a twist $A$ by a cocycle in $H$ with $A(K^{\ab})=0$ if and
only if $B^J(K^{\ab})=0$. If $H$ preserves a given $K$-polarization,
the twist carries the descended polarization.
\end{theorem}

\begin{proof}
The action on $H/J$ is trivial. Modulo $J$ every cocycle is a
homomorphism into an abelian group, so on the absolute Galois group of
$K^{\ab}$ it takes values in $J$. Under the twisting identification
we have
\begin{equation}\label{eq:fixed}
                  A^J(K^{\ab})=B^J(K^{\ab}).
\end{equation}
Here $H$ acts on the twist over $\kk$ and retains its original Galois
action by commutativity. This proves necessity.

\smallskip
\noindent\emph{Choice of places.}
For one representative $G$ of each isomorphism class of finite abelian
groups, consider over $S$ the projective
quotient
\[
          Z_G=(\cB_S)^G/(G\times H).
\]
The superscript $G$ here indexes factors. Write
$(R_r x)_g=x_{gr}$ for the regular permutations and let $H$ act
diagonally. The quotient exists projectively, for instance by using
the tensor product of translates of a relatively ample bundle and the
invariant graded ring. It has the zero section given by the zero tuple.
By Lemma~\ref{lem:quot} the hypotheses of Corollary~\ref{cor:two}
hold for all these quotients. For each member $h_i$ of a finite
generating set of $H$ choose a pair of distinct points $b_{i1},b_{i2}$
as in that corollary, with all points distinct. Choose one lift $p_{ij}$
of each in $S$. The case $H=1$ is immediate, so take generators of
orders $n_i>1$.

There is a cocycle whose value on some inertia element over each
$p_{ij}$ is $h_i$. For clarity, take $f_i\in K'^\times$ of valuation
one at $p_{i1},p_{i2}$ and valuation zero at every other point over
all the selected base points, by weak approximation. Adjoin to $K'$
roots $u_{i,\gamma}^{n_i}=\gamma(f_i)$ for every $\gamma\in\Gamma$.
The Galois group over $K'$ is the product of the corresponding cyclic
groups. At $\gamma p_{i1}$ just the indicated radicand has a simple
zero and all the others are units. Their roots are unramified there,
and inertia gives a full individual factor. The same holds at
$\gamma p_{i2}$. The group $\Gamma$ lifts by permuting the roots
by left multiplication on their second index. These prescriptions
respect all relations since the extension has the full product degree.
Use the homomorphism from the product sending the rotation of
$u_{i,\gamma}$ by $\exp(2\pi\ii/n_i)$ to $\gamma(h_i)$.
It is $\Gamma$-equivariant, hence extends to a cocycle on the
semidirect product by giving value one on the lifted $\Gamma$.
Inflate to the absolute Galois group and let $A$ be the twist.
The descent is effective by finite Galois descent for projective
varieties, using a tensor product of translates of an ample bundle.
Any preserved polarization descends as a homomorphism.

\smallskip
\noindent\emph{A section encoding every conjugate.}
The rest of the proof works for any $H$-valued cocycle having these
inertia values. Let $P\in A(N)$ for a finite abelian Galois extension
$N/K$ with group $G$. Identify $A_{\kk}$ with $B_{\kk}$ by the fixed
twisting isomorphism $\phi$ and put
\[
               x=(\phi(gP))_{g\in G}\in B^G(\kk).
\]
If $\sigma$ restricts to $r\in G$, then
\begin{equation}\label{eq:tuple}
                        \sigma x=c_\sigma^{-1} R_r x .
\end{equation}
The orbit of $x$ thus defines a $K'$-point of the generic quotient,
extending to a section $z$ of $Z_G$ over $S$ by properness. In fact
the orbit is invariant over $K$. With the convention
$(\gamma p)(f)=p(\gamma^{-1}f)$ for evaluation, one has
$(\gamma h)_{\gamma p}=h_p$. The deck transformations act on the
product by changing the base point and normalize $G\times H$, so they
induce the canonical identifications of quotient fibers. Formation
of the finite quotient commutes with passage to fibers by averaging.
Under these identifications $z$ has the same value at all lifts,
first at the generic point by \eqref{eq:tuple}, then everywhere
by separatedness.

\smallskip
\noindent\emph{Two evaluations.}
Fix $i$ and abbreviate $h=h_i$. At the chosen lifts $p_{ij}$ take
extensions of the valuations to $\kk$ and inertia elements $\sigma_j$
with $c_{\sigma_j}=h$. Write $r_j=\sigma_j|_N$. The tuple has a
reduction in $\cB_{b_{ij}}^G$ since the original variety has good
reduction there. Inertia acts trivially on the reduced tuple, whence
\begin{equation}\label{eq:inertia}
                      h\bar x_j=R_{r_j}\bar x_j
                          \qquad(j=1,2).
\end{equation}
No assumption on ramification of $N$ has been made.

Fix $\gamma\in\Gamma$ and choose $h'_1,h'_2$ independently in
$\{h,\gamma(h)\}$. The endomorphism
\begin{equation}\label{eq:product}
                 (h'_1-R_{r_1})(h'_2-R_{r_2})
\end{equation}
of $(\cB_S)^G$ commutes with $G\times H$ and induces a morphism of
$Z_G$. For each $j$ there is a lift over $b_{ij}$ at which $h'_j$
specializes to the automorphism denoted $h$ in \eqref{eq:inertia}.
Indeed the deck transformations permute the markings by the Galois
action. The quotient value can be represented by the same $\bar x_j$
there. As the two factors commute, \eqref{eq:product} applied to $z$
vanishes at the two selected lifts. Corollary~\ref{cor:two} makes
this the zero section. The set of geometric points over zero in the
finite quotient consists of the zero tuple alone. All four products
therefore annihilate the \emph{same} $x$ upstairs. Taking their
alternating sum gives
\begin{equation}\label{eq:square}
             (\gamma(h_i)-h_i)^2 x=0
                      \qquad\text{for every }i,\gamma .
\end{equation}

\smallskip
\noindent\emph{From these relations to vanishing.}
Write $e$ for the exponent of $J$. For each generator
$j=\gamma(h_i)h_i^{-1}$ we have $(j-1)^2x=0$ by \eqref{eq:square}.
Expanding $j^e$ gives
\[
                     0=(j^e-1)x=e(j-1)x .
\]
Hence $eP$ belongs to $A^J(K^{\ab})$. Assuming $B^J(K^{\ab})=0$,
we obtain $eP=0$ by \eqref{eq:fixed}.

On the original $B$ all torsion is unramified at the selected places,
because every multiplication kernel on $\cB$ is finite \'etale.
For a lift of $\gamma$ and the inertia element above $p_{i1}$, their
commutator on the twisted torsion acts by $\gamma(h_i)h_i^{-1}$,
since inertia acts by $h_i$, and conjugation on $H$ is unchanged by twisting.
Every commutator fixes $P$. It follows that $P$ is fixed by $J$, and
\eqref{eq:fixed} gives $P=0$.
\end{proof}

\begin{corollary}[The fourth-order case]\label{cor:fourth}
Suppose $H=\langle T\rangle$, $T^2=[-1]$, and $K'/K$ is quadratic
with involution $\iota$ satisfying $\iota(T)=T^{-1}=-T$. Put
$W=B[1+T]$. Choose $b_1,b_2$ as above and let $R\in K'^\times$
satisfy $\iota R=R^{-1}$ and have a simple zero at one lift of each
$b_j$. Form $u^4=R$ and twist using
\begin{equation}\label{eq:dihedral}
 \tau(u)=\ii u,\qquad s(u)=u^{-1},\qquad
 s|_{K'}=\iota,\qquad c_{\tau^j s^e}=T^j ,
\end{equation}
where $\tau$ fixes $K'$. Then $4A(K^{\ab})=0$. If
$W(K^{\ab})=0$, then $A(K^{\ab})=0$.
\end{corollary}
\begin{proof}
A simple zero gives degree four over $K'$, and $s\tau s^{-1}=\tau^{-1}$.
Thus \eqref{eq:dihedral} specifies a cocycle on a dihedral group of
order eight. The local inertia contains $\tau$ at both chosen lifts.
Equation~\eqref{eq:square} is now $(-2T)^2x=-4x=0$.
The group $W$ is defined over $K$ since $1+T^{-1}=T^{-1}(1+T)$.
It lies in $B[2]$, and $T$ acts trivially on it. Thus it is unchanged
as a Galois module by the twist. Over $K^{\ab}$ the operator $T$ is
defined and $(1+T)^2=2T$. Any nonzero rational two-torsion point
would give a nonzero point of $W$, either itself or its image under
$1+T$. This excludes all nonzero points killed by four.
\end{proof}

\section{The period obstruction}\label{sec:period}

We need a supply of fourfolds satisfying $(*)$ inside a family of
dimension only four. We include the period argument, in order to make
the construction independent of a general theorem about Jacobian
quotients.

\begin{proposition}\label{prop:three}
Consider principally polarized complex fourfolds $V$ with a
polarization-preserving automorphism $T$ such that $T^2=-1$, of
multiplicities $(2,2)$ on holomorphic differentials. Among those with
$\End^0(V)=\Q[T]$, the ones failing $(*)$ are contained in a countable
union of closed subvarieties of dimension at most three in $\cA_4$.
\end{proposition}

\begin{proof}
These fourfolds are simple by Poincar\'e reducibility. A nonconstant
map from a curve $C$ as in $(*)$ gives a surjection $J(C)\to V$.
Put the cover $q:C\to\PP^1$, the group $G$, this homomorphism, $V$
and $T$ in countably many algebraic families. Explicitly one uses fine
level structures, embedded smooth curves, and graphs with all possible
Hilbert polynomials for the maps and group actions. The equations
of group actions, faithfulness, invariance of $q$, $\deg q=|G|$ and
surjectivity of the homomorphism are constructible conditions. Work
on smooth irreducible strata containing a point with the indicated
endomorphism algebra.

Trivialize the rational cohomology locally near that point. Write
$U_Y=H^{1,0}(Y)$, $Q_Y$ for a polarization on $H^1(Y,\Q)$, and
$j:H^1(V,\Q)\to H^1(C,\Q)$ for pullback. For a tangent direction
$\xi$ the derivative of the period plane is recorded by the symmetric
form
\[
        P_{Y,\xi}(v,w)=Q_Y(\partial_\xi v,w),\qquad v,w\in U_Y .
\]
Here the derivative of a local Hodge section is taken modulo $U_Y$.
The latter is Lagrangian, so $P_{Y,\xi}(v,U_Y)=0$ means precisely
that the derivative of $v$ vanishes modulo $U_Y$. For curves,
\begin{equation}\label{eq:curve}
 P_{C,\xi}(\omega,\eta)=\ell_\xi(\omega\eta),
           \qquad \ell_\xi\in H^0(C,\omega_C^{\otimes2})^\vee .
\end{equation}
Indeed the first variation of $\omega$ in $H^1(C,\OO_C)$ is contraction
with the Kodaira--Spencer class. Pairing with $\eta$ by Serre duality
gives \eqref{eq:curve}.

Use the given polarizations to take the adjoint $j^\dagger$. For every
$\gamma\in G$ the operator $j^\dagger\gamma j$ is a flat rational
Hodge endomorphism. At our chosen point it lies in $\Q[T]$ since
rational Hodge endomorphisms of $H^1$ come from rational endomorphisms
of the complex torus. The same identity holds locally by flatness.
Write $H^1(V,\C)=H_+\oplus H_-$ for the eigenspaces of $T$ and
$U_\pm=U_V\cap H_\pm$. As $T^\dagger=T^{-1}$ the pairing is between
opposite eigenspaces. Let $e_\chi$ be the character projectors of $G$.
We have $e_\chi^\dagger=e_{\chi^{-1}}$ for the complex bilinear
pairing, and $j^\dagger e_\chi j$ is scalar on each $H_\pm$.
Choose $\chi$ with scalar $c\ne0$ on $H_-$, possible since their sum
$j^\dagger j$ is invertible by positivity. Then
\begin{equation}\label{eq:proj}
 Q_C(e_{\chi^{-1}}jv,e_\chi jw)=cQ_V(v,w),
              \qquad v\in H_+,\ w\in H_- .
\end{equation}
Both projected maps on these spaces are injective. Taking a derivative
in the first argument for $v\in U_+,w\in U_-$ gives the corresponding
identity for the period forms. This uses no equivariance of the
original homomorphism.

In $q_*\omega_C$ the two character bundles have rank one, by the
regular representation over the unramified locus. Let $E,F$ be the
line bundles generated by the projected $U_+,U_-$ inside them,
using the image sheaves. By multiplication and \eqref{eq:curve} the
pairing in \eqref{eq:proj} for period forms factors through a functional
on $H^0(\PP^1,E\otimes F)$. If a row vanishes on $U_-$, it already
vanishes on $U_+$ by $T$-invariance of $P_{V,\xi}$. The derivative of
that vector is therefore zero modulo $U_V$. Applying the flat Hodge
maps $j$ and $e_{\chi^{-1}}$ shows that its projected row pairs to zero
with all of $U_C$, in particular with $H^0(F)$. The same holds for
columns.

Choose a projected section $v$ on the first side and $w$ on the second
with disjoint zero sets. Such a choice is possible by generation.
The sequence
\[
  0\longrightarrow\OO_{\PP^1}\xrightarrow{(w,-v)}
  F\oplus E\xrightarrow{(v,w)} E\otimes F\longrightarrow0
\]
is exact and surjective on the right on global sections. Thus if the
row at $v$ and the column at $w$ vanish, the functional is zero.
These entries determine the period form and give at most $2+2-1=3$
parameters. The rank of the moduli map on a fine level space is the
dimension spanned by the period forms, by the local Siegel coordinates.
The analytic neighborhood used above meets the locus of maximum rank.
Taking the Zariski closures of the stratum images and forgetting level
proves the assertion.
\end{proof}

\section{A rational unitary quotient}\label{sec:unitary}

\subsection{The lattice}
Let $\OO=\Z[\ii]$, $\vp=1+\ii$, and take $\Lambda=\OO^4$ with
\[
 J_0=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix},\qquad
 Q(x,y)=\Rea(\bar x^{\,t}J_0y),\qquad Tx=\ii x,\qquad sx=\bar x .
\]
In real and imaginary coordinates $Q=J_0\oplus J_0$ is unimodular.
Both $T$ and $s$ preserve $Q$, and $sTs^{-1}=T^{-1}$. Put
\[
 \Gamma=\{g\in\GL_4(\OO):\bar g^{\,t}J_0g=J_0\},
                 \qquad \Gamma^*=\Gamma\rtimes\langle s\rangle .
\]
Indeed $\Gamma$ is the centralizer of $T$ in $\Sp(\Lambda,Q)$, since
$Q$ and multiplication by $\ii$ recover the skew-Hermitian pairing.

Complexify by $x\mapsto(x,\bar x)$ so that
$\Lambda_\C=\C^4\oplus\C^4$. Real conjugation interchanges the two
summands and conjugates the coordinates, whereas $s$ just interchanges
the summands. Set
\[
 \cD=\left\{Z\in M_2(\C):\frac{Z-\bar Z^{\,t}}{2\ii}>0\right\},
 \quad U_Z=\{(Zv,v):v\in\C^2\},\quad
 L_Z=U_Z\oplus U_{Z^t}.
\]
Take $L_Z$ as the $-\ii$ eigenspace of the complex structure on homology,
with polarization $-Q$. In fact $Q$ pairs the two summands by $J_0/2$
and vanishes within each. The second plane is the annihilator of the
first. Direct substitution gives $-\ii Q(w,\bar w)>0$ for
$0\ne w\in L_Z$, which is the positivity condition with these signs.
Thus we have a four-dimensional domain of principally polarized
fourfolds of the required signature. Its map to marked Siegel space is
an immersion since the first graph recovers $Z$.

For $g=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$
in $\Gamma$ the induced action is $gZ=(AZ+B)(CZ+D)^{-1}$, and $s$
acts by $Z\mapsto Z^t$. The kernel on the domain is
$Z_0=\langle T\rangle$. To see this, any rational matrix preserving
$L_Z$ for all $Z$ preserves $U\oplus U^\perp$ for every two-plane
$U\subset\C^4$, by density in the Grassmannian. The diagonal blocks
are scalar. An off-diagonal block gives a bilinear form vanishing on
every two-plane and is zero, since every two vectors belong to a
common two-plane. Thus the rational matrices in question are exactly
$\Q[T]$, whose units preserving the integral lattice are $\langle
T\rangle$. Each other rational matrix preserves $L_Z$ only on a
proper analytic subset. There are countably many. It follows that a
very general period has endomorphism ring $\OO$, already the full
ring of integers of $\Q(\ii)$.

\subsection{Level and algebraicity}
Use level $m=6$ and put
\[
 \Gamma(m)=\ker\big(\Gamma\to\GL(\Lambda/m\Lambda)\big),\quad
 X=\Gamma(m)\backslash\cD,\quad H=\Gamma^*/\Gamma(m),\quad H_0=H/Z_0 .
\]
Here $Z_0$ embeds in $H$. The group $\Gamma(m)$ is normal in
$\Gamma^*$ and torsion free by the principal congruence condition.
The action of $\Gamma^*$ on $\Lambda/m\Lambda$ has kernel $\Gamma(m)$,
since elements of $s\Gamma$ invert $T$ and $T\ne-T$ modulo $6$.

The domain is the Hermitian symmetric domain of $\mathrm{SU}(2,2)$.
The determinant of an integral unitary matrix is a Gaussian unit,
and is one on $\Gamma(m)$. The projective image of this congruence
subgroup is arithmetic in the connected adjoint group, which has no
$\mathrm{PGL}_2$ quotient. By Baily--Borel and Borel, in the form of
\cite[Proposition 3.2, Theorems 3.12 and 3.14, Remark 3.13]{Mi},
$X$ is smooth irreducible quasi-projective, $H$ acts algebraically and
the normal projective compactification $X^*$ is
\[
                  \Proj\bigoplus_{k\geq0}H^0(X,\omega_X^{\otimes k}).
\]
Its boundary has codimension at least two. Holomorphic pluricanonical
sections on $X$ agree with algebraic ones by extension across the
boundary for the reflexive powers of the canonical sheaf on the normal
compactification, followed by GAGA. The action on the ring extends the
action to $X^*$. The effective group on $X$ is $H_0$. Indeed a lift acting
trivially differs at each point from some element of $\Gamma(m)$
by a stabilizer, hence agrees on the entire domain with a single
element of $\Gamma(m)$ by countability and the analytic identity
theorem. The kernel computation on $\cD$ now applies.

\begin{proposition}\label{prop:rational}
The quotient $M=X/H_0$ is rational.
\end{proposition}
\begin{proof}
On the four matrix coordinates the Jacobian determinant of $g$ is
$\det(g)^2\det(CZ+D)^{-4}$. Indeed the differential is
$Y\mapsto(A-(gZ)C)Y(CZ+D)^{-1}$ and the block determinant gives
$\det(A-(gZ)C)=\det(g)/\det(CZ+D)$. Transposition has determinant
$-1$. Therefore
\[
          \bigoplus_{r\geq0} H^0(X,\omega_X^{\otimes 2r})^{H_0}
             =\bigoplus_{r\geq0} M_{8r}(\Gamma,1)^{\rm sym},
\]
where symmetry means invariance under transposition. Indeed
$\det(g)^{4r}=1$ and taking even powers kills the transposition sign.

By the complex graded ring theorem of Dern and Krieg \cite{DK},
as stated in Kikuta and Nagaoka
\cite[Section 2.1 and Theorem 4.2(2), pp.~220--221]{KN}, the ring
\[
 \bigoplus_{\substack{k\geq0\\k\ {\rm even}}}
 M_k(\Gamma,\det\nolimits^{k/2})^{\rm sym}
       =\C[E_4,E_6,\phi_4^2,E_{10},E_{12}]
\]
is a polynomial ring, with weights $4,6,8,10,12$. Their defining
matrix is $-J_0$, giving the same group, and at weight $8r$ the
character is trivial. Taking invariants gives the finite projective
quotient, and passing to a Veronese subring does not change $\Proj$.
Hence $X^*/H_0$ is the weighted projective space
$\PP(4,6,8,10,12)$. Its dense torus is split over $\C$, so its open
subset $M$ is rational.
\end{proof}

\section{A family over a punctured line}\label{sec:line}

\begin{proposition}\label{prop:input}
There is a principally polarized abelian fourfold $B_0$ over $k=\C(t)$,
with nonconstant moduli map, for which the following hold.
\begin{enumerate}
\item $\End_{\bar k}B_0=\Z[T]\simeq\Z[\ii]$, where $T$ preserves the
polarization and Galois acts on it through a nontrivial sign.
\item For $W_0=B_0[1+T]$, the commutator subgroup of the finite
Galois image on $W_0$ has no nonzero fixed vector.
\item On a nonempty open of the line all but countably many fibers of
the family satisfy $(*)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The marked period map defines a holomorphic map $X\to\cA_4(m)$ to
a fine moduli space with full symplectic level (choose the corresponding
value of the pairing). It is algebraic by Borel's theorem
\cite[Theorem 3.14]{Mi}. Pull back the universal principally polarized
scheme to get $\cB_X$, using \cite[Theorem 4.6 and Corollary 4.7]{MiM}.
The group $H$ acts on this scheme over its action on $X$.
Indeed the change of marking $\alpha\mapsto\alpha\circ g^{-1}$ gives
the canonical isomorphism of the underlying polarized objects. In
lattice coordinates it is the map induced by $g$ from the fiber at
$Z$ to that at $gZ$. These isomorphisms compose by the fine moduli
property. In particular $Z_0$ acts trivially on $X$ but gives the
actual automorphisms $\langle T\rangle$ on the fibers.

The map from $X$ to the coarse space $\cA_4$ is quasi-finite, by the
period immersion followed by forgetting level. In fact $M$ is
birational to its moduli image. At a point with $\End=\OO$ a polarized
isomorphism must send $T$ to $T$ or $-T$. Its lattice matrix therefore
lies in $\Gamma^*$, so the map from $M$ is generically one-to-one. The exceptional locus
for $\End=\OO$ is contained in a countable union of proper closed
algebraic subsets of $X$. Indeed use the relative graph schemes of
endomorphisms and smooth connected strata. An identity with a fixed
$a+bT$ propagates on a stratum by flatness on integral homology. A
stratum carrying an extra endomorphism cannot dominate $X$, by the
period calculation in Section~\ref{sec:unitary} and a local section
at a submersion point. For the remaining fibers Proposition~\ref{prop:three}
bounds the failure of $(*)$ by countably many closed subsets of
dimension at most three after pullback. Passing to the finite quotient
$M$ gives a countable union of proper closed exceptional sets.

Shrink $M$ to a nonempty open $M^0$ identified with an open of $\PP^4$
by Proposition~\ref{prop:rational}, with $X^0\to M^0$ a connected
finite \'etale $H_0$-torsor. Here $X^0$ is the inverse image of $M^0$.
For a general line $\ell$ the restriction of this torsor to
$U_0=\ell\cap M^0$ is connected. Indeed apply Bertini irreducibility
three times to inverse images of hyperplanes \cite[Tag 0G4F]{St}.
At each step the map is finite \'etale over an open subset of a
projective space of dimension at least two. The linear system is
base point free and two hyperplanes through a point of the open
have inverse images meeting in codimension two, with a third avoiding
that point. The sections obtained are smooth over the corresponding
linear subspaces. Choose the line also to be contained in none of the
countably many exceptional sets. This is possible over $\C$.
Every exceptional set then costs only finitely many points on the line.
We can remove further points to make $U_0$ a punctured projective line.

\smallskip
\noindent\emph{Lifting the marking.}
The action of $H$ on $\cB_X$ need not factor through $H_0$.
The connected torsor gives a surjection
$\pi_1(U_0)\twoheadrightarrow H_0$. The topological fundamental group
is free, so lifting free generators gives a homomorphism to $H$.
By the Riemann existence theorem it gives a finite \'etale $H$-torsor
$Y\to U_0$ whose quotient by $Z_0$ is the prescribed torsor. The lift
need not be surjective, and $Y$ need not be connected. With consistent
left actions there is an equivariant map $Y\to X^0$. Pull back
$\cB_X$ to $Y$ and descend by $H$. Effectivity follows, for example,
from the relatively ample line bundle $(1,\lambda)^*\cP$ on a polarized
abelian scheme, where $\cP$ is the rigidified Poincar\'e bundle and
$\lambda$ the principal polarization. This bundle is functorial under
polarized isomorphisms and induces $2\lambda$. The isomorphism $\lambda$
itself descends, giving a principal polarization. Let $B_0$ be the
generic fiber over $k=\C(\ell)$.

\smallskip
\noindent\emph{The two finite representations.}
On $H_0$ there is the surjective character $\epsilon$ of conjugation
on $T$, since $s$ sends it to $-T$ and $Z_0$ centralizes it. Thus
$T$ is defined over a nontrivial quadratic extension of $k$.
The action on $\Lambda/\vp\Lambda$ also factors through $H_0$,
since $\Gamma(m)$ and $Z_0$ act trivially, and $s$ is the identity modulo
$\vp$. This is the representation on $W_0$. In the level marking,
\[
   W_0=\ker(1+T:\Lambda/2\Lambda\to\Lambda/2\Lambda)
       =\vp\Lambda/2\Lambda \simeq \Lambda/\vp\Lambda ,
\]
the last identification being multiplication by $\vp$. It is
equivariant also for $s$ because $\bar\vp\equiv\vp\bmod 2$.
Both actions factor through $H_0$, so the possibly smaller image of
the lift in $H$ causes no loss.

The subgroup $\Sp_4(\Z)\subset\Gamma$ contains two copies of
$\SL_2(\Z)$ acting independently on the two orthogonal symplectic
planes of the standard rank-four lattice. Modulo $\vp$ these give two
copies of $\SL_2(\FF_2)\simeq S_3$. A three-cycle has no nonzero
fixed vector on its plane, and the commutator image contains the
product of the two alternating subgroups. This proves (2).

The moduli map on the line is nonconstant by quasi-finiteness.
Condition (3) is preserved by descent since the geometric fibers are
unchanged. Finally an extra geometric generic endomorphism would
extend over an open of a finite cover on which $T$ is defined. By
flatness its independence of $1,T$ would persist on the complex fibers,
contradicting the choice of the line. This proves (1).
\end{proof}

\section{Prescribed base curves and the number of examples}\label{sec:main}

\begin{proof}[Proof of Theorems~\ref{thm:main} and \ref{thm:strong}]
Use the data of Proposition~\ref{prop:input}. Let $k_1/k$ be the finite
Galois extension splitting $T$ and $W_0$. Choose a nonconstant
$t_0\in K$. For each finite intermediate field $K_i$ of $L/K$, including
$K$ itself, write $D_i$ for its smooth complete curve. The number of
these fields is at most
\[
                         \kappa=\max\{\aleph_0,[L:K]\}<\cc .
\]
Indeed each is contained in the finite extension generated by a finite
subset of a vector space basis of $L/K$, and a finite separable
extension has only finitely many intermediate fields.

\smallskip
\noindent\emph{A common base change.}
Choose $\beta\in\operatorname{PGL}_2(\C)$ so that $\beta(\infty)$
is outside the branch set of $k_1/k$. For
\[
                       t=\beta(t_0+c),\qquad c\in\C,
\]
the branch values of every $D_i\to\PP^1_t$ avoid that set after
excluding at most $\kappa$ choices of $c$. Indeed each finite branch
value in the $t_0$ coordinate excludes only finitely many translations.
The Galois closure of each $K_i/k$ is then linearly disjoint from
$k_1/k$. Their intersection would be unramified everywhere on $\PP^1$,
which has no nontrivial connected finite \'etale cover.

Write $B=B_0\otimes_k K$ and let $K'/K$ be the quadratic field of
definition of $T$, with involution $\iota$. For every $i$, the field
$K_i'=K_iK'$ is quadratic over $K_i$. The action on $W=B[1+T]$
retains its full image, so
\begin{equation}\label{eq:W}
                           W(K_i^{\ab})=0 .
\end{equation}
Indeed the absolute Galois group of the maximal abelian extension
maps onto the derived subgroup of any finite Galois image.
The good fibers in the sense of $(*)$ still form the complement of
at most countably many points on each curve, away from the finitely
many places of bad reduction.

\smallskip
\noindent\emph{Two points for all the fields.}
Use an open $U\subset D$ of good reduction where the marking is
\'etale, and take its inverse images in the curves for $K_i,K_i'$.
Choose $b_1$ in $U$ with fiber satisfying $(*)$, avoiding the branch
sets of all $D_i\to D$. For every $i$, every finite abelian $G$ up
to isomorphism and every point above $b_1$ on the curve for $K_i'$,
apply Lemma~\ref{lem:count} to the corresponding $Z_G$ of
Section~\ref{sec:twists}, with $H=\langle T\rangle$.
The union of the projections to $D$ of the zeros of all the resulting
nonzero sections has cardinal at most $\kappa$. Choose $b_2$ off this
union, with the same goodness and unramifiedness requirements.
For every $i$ a section vanishing at any one point above $b_1$ and
any one point above $b_2$ is now zero.

Choose a lift $p_j$ in the curve for $K'$ of each $b_j$. Take
$h_0\in K'^\times$ with a simple zero at $p_j$ and a unit at
$\iota p_j$, for $j=1,2$. These conditions are possible by weak
approximation. Set $R=h_0/\iota(h_0)$ and use \eqref{eq:dihedral} to
twist $B$ over $K$. The prescribed simple zeros remain simple on
every marked curve for $K_i'$. The same dihedral cocycle restricts to
the indicated cocycle there, since the simple zero gives degree four
over $K_i'$ and the marking is still quadratic. Corollary~\ref{cor:fourth}
and \eqref{eq:W} give
\[
                               A(K_i^{\ab})=0\qquad\text{for every }i .
\]
Any finite abelian extension of $L$, together with a point defined
over it, descends to a finite abelian extension of some $K_i$.
For instance, take a primitive element and descend its minimal
polynomial, the expressions of all its conjugates in that element,
and the coordinates of the point. Irreducibility over $L$ implies
irreducibility over the smaller field, and the multiplication table
of the automorphisms is unchanged. Hence $A(L^{\ab})=0$.

The twisting automorphisms preserve the principal polarization.
Geometrically the endomorphism ring is the maximal order $\Z[\ii]$.
Its commutativity makes the Galois action independent of the twist.
The nontrivial sign persists over $L$ since otherwise $K'$ would lie
in some $K_i$. Thus $\End_L A=\End_K A=\Z$. The geometric endomorphism
algebra is a field, proving absolute simplicity. If $A_{\kk}$ were
isogenous to a constant variety, take an isogeny from that variety.
Its finite kernel would be constant, as would the polarization on the
quotient by rigidity of homomorphisms of abelian varieties over
algebraically closed extensions \cite[Theorem 3.19]{Co}. This contradicts the nonconstant
moduli map.

\smallskip
\noindent\emph{Geometric isogeny classes.}
There are $\cc$ admissible translations $c$. They have distinct
geometric polarized moduli points. Indeed take a rational function on
the moduli image whose pullback along $B_0$ and $\beta$ is a
nonconstant $f(t)\in\C(t)$. Equality would give
$f(t_0+c)=f(t_0+c')$, impossible for a nonzero additive period of a
nonconstant rational function in characteristic zero. Each geometric
isogeny class has only countably many polarized isomorphism classes.
Indeed, there are countably many finite subgroups, and the homomorphism
group of a fixed quotient into its dual is finitely generated. Hence there are
$\cc$ geometric isogeny classes.

\smallskip
\noindent\emph{Twists in one geometric class.}
Fix one translation and its $h_0$. Choose $q=r-\iota r$ by weak approximation
with $r(p_j)=1$ and $r(\iota p_j)=0$. Then $q$ is nonconstant and
$\iota q=-q$. Replace $h_0$ by $h_a=h_0(q-a)$
and put $R_a=h_a/\iota(h_a)$. Exclude the finitely many values that
could change the prescribed local behavior or give a nonreduced
fiber, and exclude zero. The fiber $q=a$ can also be required to
avoid all ramification of the curves for $K_i'$ over that for $K'$,
at the cost of at most $\kappa$ further exclusions. Take $\cc$ values
distinct up to sign. For any two of them, $R_a/R_b$ has a simple zero
at a point of $q=a$, still simple over every $K_i'$.

Over $L'=LK'$ the two twisting characters differ by the Kummer
character of $R_a/R_b$. The field obtained by adjoining its fourth
root to $L'$ has degree four over $L'$, since any degree drop would occur
at a finite stage, where the simple zero rules it out. It is dihedral
of order eight over $L$, by inversion under the marking involution.
In particular the two characters differ on the absolute Galois group
of $L^{\ab}$. That group fixes all geometric endomorphisms of $B$.
A homomorphism between the twists over $L^{\ab}$ would therefore be
an element of $\Z[\ii]$ intertwining two distinct scalar characters.
It must vanish. This proves the asserted multiplicities. The total
number of $K$-isomorphism classes is at most $\cc$ by finite
presentation.
\end{proof}

\section{Consequences}\label{sec:consequence}

\subsection{Isogenies and changes of field}

\begin{corollary}\label{cor:isogeny}
For the examples constructed above, put $F=L^{\ab}$. If an abelian
variety $Y/F$ is $F$-isogenous to a power of $A$, then $Y(F)=0$.
\end{corollary}
\begin{proof}
An isogeny $Y\to A^m$ shows that $Y(F)$ is torsion. For each prime
$\ell$ there is an element of the absolute Galois group of $F$ acting
without nonzero fixed vectors on $A[\ell]$. For odd $\ell$ take the
commutator of a lift of the nontrivial marking involution over $L$
with an inertia element giving the fourth-order rotation at the first
chosen point. More explicitly, fix a prolongation of the place to
$\kk$. Every finite subfield $K_i$ is unramified at this point, so
the absolute inertia group fixes $L$. Its chosen element acts as $T$
on twisted torsion, since the original variety has good reduction.
The commutator acts by $T^{-2}=-1$.

For $\ell=2$ the finite image on $W$ over $L$ is still the full
image, by disjointness at every finite stage. Its derived group contains
a simultaneous three-cycle on each of the two planes in
Proposition~\ref{prop:input}. Lift this element to the absolute Galois
group of $F$. Since $LK'\subset F$, the lift commutes with $T$.
It has no nonzero fixed vector on $W$, hence none on $A[2]$ by
$(1+T)^2=2T$. For each prime let $\sigma$ be the resulting
element. Then $\sigma-1$ is bijective on $A^m[\ell^r]$ for all $r$,
by finiteness and the absence of nonzero fixed points of order $\ell$.
It is also bijective on their finite images under an isogeny $A^m\to Y$.
These images exhaust the geometric $\ell$-primary torsion. Indeed any
preimage of a torsion point is torsion since the kernel is finite, and
one may take the $\ell$-primary part of that preimage. This proves the claim.
\end{proof}

\begin{corollary}\label{cor:nonlarge}
Suppose $L/K$ is algebraic of degree less than $\cc$ and
$K\subseteq F\subseteq L^{\ab}$. Every algebraic extension $E/F$ of
degree less than $\cc$ fails to be large. In particular $K^{\ab}$ is
not large. The result also applies when $L$ is the maximal extension
of $K$ unramified outside a fixed set of fewer than $\cc$ points.
\end{corollary}
\begin{proof}
Fix an $F$-basis $\mathcal S$ of $E$ and let $M=L(\mathcal S)$
in the common algebraic closure. Every element of $\mathcal S$ is
algebraic over $K$, so
\[
 [M:K]\leq\max\{\aleph_0,[L:K],|\mathcal S|\}<\cc,\qquad
 E\subseteq ML^{\ab}\subseteq M^{\ab}.
\]
The last inclusion follows by base change of abelian extensions.
Apply Theorem~\ref{thm:strong} over $K$ with the prescribed extension
$M$. The resulting smooth geometrically integral fourfold has just
one point over $E$. Over a large field a smooth variety with a
rational point has Zariski dense rational points
\cite[Proposition 2.1]{BF}. For the last assertion each finite cover
has only finitely many branch points. For fixed branch set there are
countably many covers by the Riemann existence theorem and finite
generation of the topological fundamental group. The compositum
therefore has degree less than $\cc$.
\end{proof}

\subsection{More variables and other constant fields}
The examples also retain a geometric obstruction independently of
their arithmetic.

\begin{proposition}\label{prop:variables}
For the fourfolds constructed in the proof of Theorem~\ref{thm:strong},
every morphism over
$\kk$ from an abelian Galois cover of $\PP^1$ to $A_{\kk}$ is
constant. In particular, for $r\geq1$,
\[
             A\big(L(t_1,\ldots,t_r)^{\ab}\big)=0 .
\]
\end{proposition}
\begin{proof}
A counterexample to the first assertion is defined over a finite
extension of $K$. After a further finite extension untwisting $A$,
spread the smooth curve, group action, finite map and nonconstant
morphism over a nonempty open of the resulting complex curve.
Faithfulness and the degree of the cover persist after shrinking, as
does nonconstancy. This contradicts $(*)$ on all but countably many
fibers of $B$.

Let a point be defined over a finite abelian extension of
$L(t_1,\ldots,t_r)$. Extend constants to $\kk$ and take a field
component. A nonconstant point would give a nonconstant map to
$A_{\kk}$ on a finite \'etale abelian cover of an open of affine
space. Take a tangent vector with nonzero differential and restrict
to the line in its projected direction. The component through the
point is Galois over an open of the line with group its stabilizer.
After completion this contradicts the first assertion. Thus the point
is constant in the variables. The relative algebraic closure of $L$
inside the original finite abelian extension is abelian over $L$,
by regularity of the purely transcendental extension. Hence the point
belongs to $A(L^{\ab})$.
\end{proof}

\begin{theorem}\label{thm:constants}
Let $F$ be a field containing $\C$, and $D/F$ a smooth projective
geometrically integral curve. There exists a principally polarized
fourfold $A/F(D)$ with geometric endomorphism ring $\Z[\ii]$,
endomorphism ring $\Z$ over $F(D)$, and
\[
                     A\big(\overline F(D)^{\ab}\big)=0 .
\]
It is absolutely simple and geometrically nonisogenous to a variety
over $\overline F$. Consequently every function field of positive
finite transcendence degree finitely generated over $\C$ admits such
a fourfold with trivial point group over its maximal abelian extension.
\end{theorem}

\begin{proof}
We give the field transfer argument because an arbitrary $D/F$ need
not have an $F$-rational point. Choose a nonconstant $t_0\in F(D)$.
Fix a model of the rational family, its polarization, the quadratic
marking $q^2=d(t)$ and the automorphism $T$ over a finitely generated
subfield $E_0\subset\C$ of characteristic zero containing $\ii$.
Include the fixed transformation $\beta$ of Section~\ref{sec:main}
in this data. Take $E\subset F$ finitely generated over $E_0$ over
which $D$ and $t_0$ are defined. Embed $E$ into $\C$ fixing $E_0$.
Work first on the resulting complex curve.

In the proof of Theorem~\ref{thm:main} choose $c$ transcendental over
the image of $E$. On the marked curve $q$ is nonconstant and
$\iota q=-q$. The two good points can be chosen with values
$a_j=q(p_j)$ algebraically independent over $E(c)$. Indeed at each
stage only countably many points have been excluded, and avoiding
algebraic values over the preceding countable field costs only
countably many more. Avoid also the ramification points of $q$, its
zeros and poles, and opposite or equal values. We may now take
\[
              h_0=(q-a_1)(q-a_2),\qquad R=h_0/\iota(h_0).
\]
It has the required local behavior. All descent data for this example
are defined over the field of the curve with constants
$E(c,a_1,a_2)$. Transport this field into $F$ by taking three elements
of $\C\subset F$ algebraically independent over the original $E$,
and using the original inclusion on $E$.

For precision, if data over a finitely generated constant field give
zero points other than the origin over the maximal abelian extension
after one embedding of the constants into $\C$, the same holds after
any extension of the constants. Otherwise a finite abelian extension
and a nonzero point descend to a finitely generated extension of the
field of constants, by the primitive element argument in
Section~\ref{sec:main}. Embed those finitely many new constants into
$\C$ extending the given embedding. After extending to $\C$ any field
component is abelian over the complex function field, and the point
remains nonzero. This is a contradiction. Apply this to the transported
model over $E_*=E(c,a_1,a_2)$ with constants extended to $\overline F$.
The two geometric endomorphism rings are obtained from the same one
over an algebraic closure of $E_*(D)$, by \cite[Theorem 3.19]{Co}.
The marking remains nonsplit over $\overline F(D)$, since a square root
would likewise descend to finitely many constants and give one on the
complex curve. The moduli map remains nonconstant. These facts give
the other assertions.

Finally choose all but one element of a transcendence basis for the
given function field over $\C$ and take the relative algebraic closure
of the field they generate over $\C$. Over this constant field the
function field is that of a geometrically integral curve. Use the
result just proved and base change finite abelian extensions to the
algebraic closure of the constants.
\end{proof}

\begin{remark}
A single complex example, including its endomorphism and polarization
data, also descends to a curve over a finitely generated subfield of
$\C$. A point over a finite abelian extension downstairs would persist
on a field component after extension of constants. This gives examples
over fields finitely generated over $\Q$ of positive transcendence
degree. The argument uses a transcendental variable throughout.
\end{remark}


\begin{thebibliography}{MiM}
\raggedright
\bibitem[BF]{BF}
L. Bary-Soroker and A. Fehm,
\emph{Open problems in the theory of ample fields},
S\'emin. Congr. \textbf{27} (2013), 1--11. \arxiv{1106.1310}.

\bibitem[Co]{Co}
B. Conrad, \href{https://math.stanford.edu/~conrad/papers/Kktrace.pdf}{\emph{Chow's $K/k$-image and $K/k$-trace, and the Lang--N\'eron theorem}},
Enseign. Math. (2) \textbf{52} (2006), 37--108.

\bibitem[DK]{DK}
T. Dern and A. Krieg, \emph{Graded rings of Hermitian modular forms of
degree 2}, Manuscripta Math. \textbf{110} (2003), 251--272.
\href{https://doi.org/10.1007/s00229-002-0339-z}{doi:10.1007/s00229-002-0339-z}.

\bibitem[DT]{DT}
P. Dolce and F. Tropeano, \emph{Mordell--Weil groups over unramified
abelian extensions of function fields}, preprint, 31 December 2026.
\arxiv{2612.22835v2}.

\bibitem[FJ]{FJ}
G. Frey and M. Jarden, \emph{Approximation theory and the rank of
abelian varieties over large algebraic fields},
Proc. London Math. Soc. (3) \textbf{28} (1974), 112--128.
\href{https://doi.org/10.1112/plms/s3-28.1.112}{doi:10.1112/plms/s3-28.1.112}.

\bibitem[KN]{KN}
T. Kikuta and S. Nagaoka,
\emph{On Hermitian modular forms mod $p$},
J. Math. Soc. Japan \textbf{63} (2011), 211--238.
\href{https://doi.org/10.2969/jmsj/06310211}{doi:10.2969/jmsj/06310211}.

\bibitem[Maz]{Maz}
B. Mazur, \emph{Heuristics in arithmetic---and randomness},
\href{https://bpb-us-e1.wpmucdn.com/sites.harvard.edu/dist/a/189/files/2023/01/Heuristics-in-Arithmetic-and-randomness.pdf}{Basic Notions Lectures}, slides 141--145.

\bibitem[Mi]{Mi}
J. S. Milne,
\href{https://www.jmilne.org/math/xnotes/svi.pdf}{\emph{Introduction to Shimura varieties}},
revision of 16 September 2017, Section 3.

\bibitem[MiM]{MiM}
J. S. Milne,
\href{https://www.jmilne.org/math/xnotes/svh100.pdf}{\emph{Shimura varieties and moduli}},
version 1.00, 1 December 2010, Section 4.

\bibitem[Pe]{Pe}
S. Petersen, \emph{On a question of Frey and Jarden about the rank of
Abelian varieties}, J. Number Theory \textbf{120} (2006), 287--302.
\href{https://doi.org/10.1016/j.jnt.2005.12.006}{doi:10.1016/j.jnt.2005.12.006}.

\bibitem[St]{St}
The Stacks Project Authors, \emph{The Stacks Project},
Tags \href{https://stacks.math.columbia.edu/tag/0C5H}{0C5H},
\href{https://stacks.math.columbia.edu/tag/0BFP}{0BFP} and
\href{https://stacks.math.columbia.edu/tag/0G4F}{0G4F}.

\bibitem[Ul]{Ul}
D. Ulmer, \emph{Rational curves on elliptic surfaces},
J. Algebraic Geom. \textbf{26} (2017), 357--377. \arxiv{1407.7845v3}.
\end{thebibliography}
\end{document}